\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Upper bounds on the random k-SAT threshold for k = 4, 5, 6, 7 from exact interpolation certificates},pdfauthor={Yan Ru Pei},pdfkeywords={random k-SAT, satisfiability threshold, interpolation method, computer-assisted proof, exact rational arithmetic}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lettered}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}[1]{\mathbf 1\{#1\}}
\newcommand{\Ef}{\mathcal E}
\newcommand{\Min}{\operatorname{Min}}
\newcommand{\Poi}{\operatorname{Poisson}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\ip}[1]{\langle #1\rangle}
\newcommand{\codeDOI}{10.5281/zenodo.24122327}

\title{Upper bounds on the random $k$-SAT threshold\\ for $k=4,5,6,7$ from exact interpolation certificates}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24122329}{doi:10.5281/zenodo.24122329}}

\begin{document}
\maketitle

\begin{abstract}
We prove that a random $k$-SAT formula with $n$ variables and $\lfloor\alpha n\rfloor$ clauses is
unsatisfiable with high probability when $\alpha\ge 9.9325$ for $k=4$, $\alpha\ge 21.1175$ for $k=5$,
$\alpha\ge 43.372$ for $k=6$ and $\alpha\ge 87.786$ for $k=7$. In each case every assignment violates a
linear number of clauses with high probability. The best previous rigorous upper bounds we know are
$10.217$, $21.33$ and $87.88$ for $k=4,5,7$; we found no published bound for $k=6$. Each new value lies
within $0.002$ of a cavity-method prediction of Mertens, M\'ezard and Zecchina. The proof extends
Vorobyev's recent interpolation bound for random $3$-SAT to clauses of any length $k\ge3$. This reduces
unsatisfiability to the negativity of an explicit functional of a finitely supported law. We certify that
negativity in exact rational arithmetic, and each value is checked by three separately written programs
that share no code.
\end{abstract}

\section{Introduction}\label{sec:intro}

Fix $k\ge3$. The random formula $F_k(n,m)$ has $n$ Boolean variables and $m$ independent clauses. Each
clause is a uniformly random ordered $k$-tuple of distinct variables, and each literal is negated
independently with probability $\frac12$. Repeated clauses are allowed; Theorem~\ref{thm:main} also
covers the model without them. For a formula $F$ let $\Ef(F)$ be the minimum, over all $2^n$ assignments,
of the number of violated clauses. So $F$ is satisfiable if and only if $\Ef(F)=0$.

Two recent preprints prove that a limiting satisfiability threshold $\alpha_k$ exists for every $k\ge3$:
Carenini~\cite{Car26} and, by a different argument,~\cite{OAI235}; see~\cite{Gam26} for an exposition of
the latter. For $k\ge k_0$, with $k_0$ a large constant that is not explicit, Ding, Sly and
Sun~\cite{DSS22} proved that $\alpha_k$ equals the one-step replica-symmetry-breaking (cavity)
prediction~\cite{MPZ02,MMZ06}. For small $k$ the value of $\alpha_k$ is not known rigorously. For $k=3$,
Vorobyev~\cite{Vor26} recently proved $\alpha_3\le4.268$ with an interpolation argument and an exact
rational certificate. This brought the rigorous bound close to the cavity value $4.26675\pm0.00015$
of~\cite{MMZ06}; the previous bound was $4.4898$~\cite{DKMP09}. His software release~\cite{Vor26b} further
certifies $4.266785$.

This note carries out Vorobyev's method for $k=4,5,6,7$. Our main result is Theorem~\ref{thm:main};
Table~\ref{tab:headline} compares it with earlier bounds and with the cavity predictions. None of our
results uses the existence of $\alpha_k$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
$k$ & this paper & previous upper bound & cavity method~\cite{MMZ06}: population / series\\
\midrule
4 & $9.9325$ & $10.217$~\cite{DB97} (as quoted in~\cite{DDHM12}); $10.23$~\cite{AP04} & $9.931$ / $9.938$\\
5 & $21.1175$ & $21.33$~\cite{AP04} & $21.117$ / $21.118$\\
6 & $43.372$ & none located (Remark~\ref{rem:k6}) & $43.37$ / $43.372$\\
7 & $87.786$ & $87.88$~\cite{AP04} & $87.79$ / $87.785$\\
\bottomrule
\end{tabular}
\caption{Densities at and above which $F_k(n,\lfloor\alpha n\rfloor)$ is unsatisfiable with high
probability (Theorem~\ref{thm:main}). The last column gives the non-rigorous predictions of $\alpha_k$
in~\cite[Table~1]{MMZ06}: population dynamics, and the seventh-order series in $2^{-k}$. They are for
comparison only.}
\label{tab:headline}
\end{table}

\begin{theorem}[main]\label{thm:main}
For each $k\in\{4,5,6,7\}$ and each $\alpha$ at least the value in the column ``this paper'' of
Table~\ref{tab:headline}, with high probability $F_k(n,\lfloor\alpha n\rfloor)$ is unsatisfiable and every
assignment violates at least $c_kn$ clauses, for a constant $c_k>0$ that depends only on $k$. The same
holds when repeated clauses are forbidden.
\end{theorem}

The proof combines two ingredients. Theorem~\ref{thm:A} reduces unsatisfiability to the sign of an
explicit functional $\Psi_T$, and Theorem~\ref{thm:B} certifies that sign by computer.

\subsection{The functional and the reduction}

A \emph{rate law} is a finitely supported probability law $\rho$ on $[0,1)$. Let $R,R_1,R_2,\dots$ be
independent with law $\rho$. For $\alpha>0$ and integers $k\ge2$ and $T\ge1$ define
\begin{gather}
\nu_j=\E\bigl(1-R_2\cdots R_k\bigr)^j\ \ (j\ge0),\qquad
M_j=\exp\Bigl(\frac{k\alpha}{2}(\nu_j-1)\Bigr),\qquad
\mu_t=\sum_{j=0}^{t}(-1)^j\binom tj M_j, \notag\\
\Psi_T(k,\alpha,\rho)=-\sum_{t=1}^{T}\frac{\mu_t^2}{t}-(k-1)\,\alpha\,\E\log\bigl(1-R_1\cdots R_k\bigr).
\label{eq:Psi}
\end{gather}
Here $\nu_j$ is a moment of a product of $k-1$ independent rates, and the logarithm involves a product of
$k$ rates. We call the two terms of~\eqref{eq:Psi} the \emph{site part} and the \emph{clause part}. For
$k=3$ this is Vorobyev's functional~\cite[(16), (20)]{Vor26}: $3\alpha/2$ becomes $k\alpha/2$ and the
coefficient $2\alpha$ becomes $(k-1)\alpha$.

\begin{lettered}[interpolation bound for random $k$-SAT]\label{thm:A}
Let $k\ge3$, $\alpha>0$, $T\ge1$, and let $\rho$ be a rate law with $\Psi_T(k,\alpha,\rho)<0$. Let
$0<\varepsilon\le-\Psi_T(k,\alpha,\rho)$, and put $y=\log(4T/\varepsilon)$ and $c=\varepsilon/(2y)$.
Then for every $\alpha'\ge\alpha$:
\begin{enumerate}
\item $\Pp\bigl(\Ef(F_k(n,\lfloor\alpha'n\rfloor))\ge cn/2\bigr)\to1$ as $n\to\infty$;
\item in particular, $\Pp\bigl(F_k(n,\lfloor\alpha'n\rfloor)\text{ is satisfiable}\bigr)\to0$.
\end{enumerate}
Quantitatively, for all $n\ge n_0(k,\alpha,\varepsilon,T)$,
\begin{equation}\label{eq:quant}
\Pp\bigl(\Ef(F_k(n,\lfloor\alpha n\rfloor))<cn/2\bigr)\le e^{k(k-1)\alpha}\,\frac{4\alpha}{c^2n}.
\end{equation}
Items~1 and~2 also hold for the model without repeated clauses.
\end{lettered}

For $k=3$ this is the reduction behind Vorobyev's Theorem~1.1~\cite[\S\S5--7]{Vor26}, which likewise uses
a certified bound $\Psi_{128}\le-\varepsilon$, $\varepsilon=10^{-5}$~\cite[(22)]{Vor26}. This form lets a
certified upper bound on $\Psi_T$ be used directly.

\subsection{The certificates}

\begin{lettered}[certificates; computer-assisted]\label{thm:B}
For each row of Table~\ref{tab:cert}, $\Psi_T(k,\alpha,\rho)$ is at most the value in the column headed
``certified $\Psi_T(k,\alpha,\rho)\le$''.
\end{lettered}

\begin{table}[ht]
\centering
\begin{tabular}{@{}cccccc@{}}
\toprule
$k$ & $\alpha$ & $T$ & law & certified $\Psi_T(k,\alpha,\rho)\le$ & role\\
\midrule
4 & $9.9325$ & 512 & $\rho_4$ & $-5.9911\cdot10^{-6}$ & main bound\\
4 & $9.933$ & 512 & $\rho_4'$ & $-2.3471\cdot10^{-5}$ & three-atom decimal law\\
5 & $21.1175$ & 512 & $\rho_5$ & $-6.8148\cdot10^{-6}$ & main bound\\
5 & $21.118$ & 512 & $\rho_5'$ & $-7.9502\cdot10^{-6}$ & three-atom decimal law\\
6 & $43.372$ & 512 & $\rho_6$ & $-3.0769\cdot10^{-6}$ & main bound\\
7 & $87.786$ & 1024 & $\rho_7$ & $-3.1533\cdot10^{-6}$ & main bound\\
7 & $87.79$ & 1024 & $\rho_7$ & $-3.3580\cdot10^{-5}$ & see \S\ref{sec:cavity}\\
3 & $4.268$ & 128 & $\rho_3$ & $-1.1202\cdot10^{-5}$ & reproduces~\cite[\S6.2]{Vor26}\\
\bottomrule
\end{tabular}
\caption{Certified values. The rate laws are listed in Table~\ref{tab:laws} (\S\ref{sec:reduction}). Each
bound is the larger of two exact rational upper bounds, computed by two separately written programs
(\S\ref{sec:cert}) and rounded up to five significant digits. A third program confirms each row with a
two-sided enclosure (Table~\ref{tab:verify}).}
\label{tab:cert}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:A} to the rows of Table~\ref{tab:cert} marked ``main bound'', with $\varepsilon$
the absolute value of the certified bound of Theorem~\ref{thm:B}. Items~1 and~2, at every
$\alpha'\ge\alpha$, give the claim with $c_k=c/2$, and the last sentence of Theorem~\ref{thm:A} gives the
model without repeated clauses.
\end{proof}

\begin{remark}[$k=6$]\label{rem:k6}
We did not find a published upper bound for random $6$-SAT; the table of~\cite{AP04} skips $k=6$. The
first-moment bound is $\log2/(-\log(1-2^{-6}))\approx44.014$. A sharper comparison counts satisfying
assignments that are locally maximal under single flips~\cite{KKKS98}. For general $k$ the resulting
first-moment condition is $(1-2^{-k})^{\alpha}\bigl(2-e^{-k\alpha/(2^k-1)}\bigr)<1$. We evaluated its root:
$4.666$ at $k=3$ (the value $4.667$ of~\cite{KKKS98}), and $10.2246$, $21.3228$ and $87.8724$ at
$k=4,5,7$, which rounded up are the entries $10.23$, $21.33$ and $87.88$ of~\cite{AP04}. At $k=6$ the root
is $43.5082$. This is our evaluation, not a published bound, and it is not used in any proof. The refined
count of~\cite{DB97} gives $10.217$ at $k=4$~\cite[p.~6]{DDHM12}, below $10.2246$, so a bound of that type
at $k=6$ would likely lie slightly below $43.508$. We did not read~\cite{DB97} beyond the value quoted
in~\cite{DDHM12}, nor any explicit $k$-SAT values computed with the energetic interpolation
of~\cite{AM12}.
\end{remark}

At $k=7$ the certified $87.786$ lies between the two cavity estimates $87.785$ and $87.79$
of~\cite[Table~1]{MMZ06}; \S\ref{sec:cavity} discusses this case.

\subsection{Credits and relation to earlier work}

The proof of Theorem~\ref{thm:A} in Section~\ref{sec:proof} is Vorobyev's argument~\cite[\S\S2--7]{Vor26},
written for $k$ literals; each step names the part of~\cite{Vor26} it adapts. The changes for general $k$
are confined to three places:
\begin{itemize}
\item the weights $(k-1)^{N-j}$ and the law $\Bin(N,1/k)$ in Lemma~\ref{lem:comparison};
\item the $\Poi(k\alpha n)$ site count and the products $R_2\cdots R_k$ in Lemma~\ref{lem:site};
\item the conditioning constant $e^{k(k-1)\alpha}$ in \S\ref{sec:fixed}.
\end{itemize}
The local inequality of Lemma~\ref{lem:local} uses, for general $k$, a known polynomial remainder (see
below). The certificate method of Section~\ref{sec:cert} likewise ports~\cite[\S6]{Vor26} to general $k$.
We regard the general-$k$ reduction as routine. The new content is the certificates and their
verification.

Vorobyev's scheme is a zero-temperature, combinatorial form of the interpolation method for diluted spin
systems. Franz and Leone~\cite{FL03} adapted Guerra's interpolation~\cite{Gue03} to diluted spin systems
and obtained replica-symmetry-breaking bounds for them, including random $k$-SAT with $k$ even. Panchenko
and Talagrand~\cite{PT04} derived these bounds, for even clause size, from a single general principle.
That the argument applies to $k$-SAT for every $k$ was observed by Talagrand~\cite{Tal11}
(see~\cite[p.~5]{Pan26}), and Lelarge and Oulamara~\cite{LO18} prove the bounds whenever the clause size is
even or the clause functions are nonnegative~\cite[Condition~(4)]{LO18}, which covers $k$-SAT for every
$k$. Vorobyev's version also builds on the energetic interpolation of Achlioptas and
Menchaca-M\'endez~\cite{AM12}. The polynomial $B^k-kBC^{k-1}+(k-1)C^k$ of Lemma~\ref{lem:local} is the
interpolation remainder of~\cite{FL03} and~\cite[(30)]{LO18}; Vorobyev's cubic local inequality is its
case $k=3$. A recent preprint of Panchenko proves the matching bound, and hence the M\'ezard--Parisi
formula for the free energy of random $k$-SAT at positive temperature~\cite[Thm.~2.1]{Pan26}. Such
variational formulas give numerical threshold bounds only after a trial law is chosen and the resulting
functional is evaluated rigorously. Achlioptas and Menchaca-M\'endez~\cite{AM12} did this with a
one-parameter trial model; Vorobyev did it with a three-atom law for $k=3$, and this note does it for
$k=4,\dots,7$. The cavity values of~\cite{MMZ06} serve only as comparison and as a consistency check
(\S\ref{sec:discussion}); no proof uses them.

\paragraph{Organization.} Section~\ref{sec:proof} proves Theorem~\ref{thm:A}. Section~\ref{sec:cert}
proves Theorem~\ref{thm:B}: it reduces each row to finite integer arithmetic, describes the three
programs, and explains how to reproduce the runs from the companion archive~\cite{code}.
Section~\ref{sec:discussion} compares the bounds with the cavity predictions and lists what is not
covered.

\section{Proof of the interpolation bound}\label{sec:proof}

Throughout this section $k\ge2$ is fixed (we need $k\ge3$ only for the no-repeat variant in
\S\ref{sec:fixed}), $\rho$ is a rate law, $y>0$ and $q=1-e^{-y}$.

\subsection{\texorpdfstring{Rows, clauses and sites (\cite[\S2]{Vor26})}{Rows, clauses and sites}}

A \emph{seed} is a triple $x=(i,J,R)$ of independent random variables: $i$ is uniform in $\{1,\dots,n\}$,
$J\in\{0,1\}$ is a fair bit (the value of variable $i$ that falsifies the literal), and $R$ has law $\rho$.
A \emph{row} is a $k$-tuple $(x_1,\dots,x_k)$ of independent seeds. A row defines two constraints.
\begin{itemize}
\item Its \emph{clause} is violated by $\sigma\in\{0,1\}^n$ when $\sigma_{i_l}=J_l$ for every $l$. Variable
positions may repeat, and the rates are ignored.
\item Its \emph{site} is violated when $\sigma_{i_1}=J_1$ and $W=1$. Here $W\in\{0,1\}$ is a coin with
$\Pp(W=1\mid\text{row})=R_2\cdots R_k$, independent of everything else. Vorobyev, at $k=3$, tosses two
coins, one per rate; only their product enters, so one coin $W$ is equivalent.
\end{itemize}
Sites are the one-variable constraints of~\cite[\S4]{LO18}; cf.~\cite[\S4]{AM12}.

Consider $K$ clauses and $L$ sites built from independent rows, and let $a$ be the vector of site coins.
Let $V_a(\sigma)$ be the number of violated constraints and $\Ef_a=\min_\sigma V_a(\sigma)$. Write $\E_a$
for the average over the coins with the rows fixed. Define
\[
Z_y=\E_a e^{-y\Ef_a},\qquad \Phi_y=\log Z_y,\qquad f(K,L)=\E\,\Phi_y,
\]
where the last expectation is over the rows. This places the logarithm between the two averages, as
in~\cite[(4)]{Vor26}. Since $0\le\Ef_a\le K+L$ and adding one constraint raises every $\Ef_a$ by $0$ or $1$,
each increment of $\Phi_y$, and hence of $f$, in either coordinate lies in $[-y,0]$~\cite[(5)]{Vor26}.
Moreover $f(0,0)=0$.

\paragraph{Insertion identity (\cite[(1)--(2)]{Vor26}).} Let $V:\{0,1\}^n\to\{0,1,2,\dots\}$ have
minimum $\Ef(V)$ and set of minimizers $\Min(V)$, and let $P\subseteq\{0,1\}^n$. Then
$\Ef(V+\mathbf 1_P)=\Ef(V)+\ind{\Min(V)\subseteq P}$. Indeed, if some minimizer avoids $P$ the minimum is
unchanged. Otherwise every minimizer gains one violation, and every other assignment already has value at
least $\Ef(V)+1$. Consequently
\begin{equation}\label{eq:insertion}
e^{-y\Ef(V+\mathbf 1_P)}=e^{-y\Ef(V)}\bigl(1-q\,\ind{\Min(V)\subseteq P}\bigr).
\end{equation}

\subsection{\texorpdfstring{The local inequality (\cite[Lemma~3.1]{Vor26})}{The local inequality}}

\begin{lemma}\label{lem:local}
Let $d_y=\E\log(1-q\,R_1\cdots R_k)$. For all $K,L\ge0$,
\begin{equation}\label{eq:local}
f(K+1,L)-k\,f(K,L+1)+(k-1)\,f(K,L)+(k-1)\,d_y\le0.
\end{equation}
\end{lemma}

\begin{proof}
Fix the existing rows. Let $\mu_y(a)=\Pp(a)\,e^{-y\Ef_a}/Z_y$, and write $\ip{\cdot}$ for expectation under
$\mu_y$. For a seed $x=(i,J,R)$ put $b(x,a)=\ind{\sigma_i=J\text{ for every }\sigma\in\Min(V_a)}$. It
depends on $x$ only through $(i,J)$.

\emph{A new clause.} An assignment violates the clause of a row exactly when it falsifies all $k$
literals. So ``every minimizer violates the clause'' means ``for every $l$, every minimizer falsifies
literal $l$''. The two universal quantifiers commute, so this event is $\prod_lb(x_l,a)=1$. By
\eqref{eq:insertion}, adding the clause changes $\Phi_y$ by $\Delta_C=\log\bigl(1-q\ip{\prod_{l=1}^kb(x_l,a)}\bigr)$.

\emph{A new site.} Its coin $W$ is independent of $a$. Applying \eqref{eq:insertion} for each value of
$W$ and averaging $W$ gives $\Delta_S=\log\bigl(1-q\ip{b(x_1,a)}R_2\cdots R_k\bigr)$.

For $z\in[0,1]$, $\log(1-qz)=-\sum_{h\ge1}q^hz^h/h$, and this series is dominated by
$\sum_hq^h/h=y$ uniformly in $z$. So it may be averaged term by term. Fix $h\ge1$, let $a^1,\dots,a^h$ be
independent samples from $\mu_y$, and write $\ip{\cdot}_h$ for their joint expectation. Set
\[
B_h=\E_x\prod_{s=1}^hb(x,a^s)\in[0,1],\qquad C_h=\E R^h\in[0,1].
\]
Here $B_h$ is a function of $a^1,\dots,a^h$, and $\E_x$ averages over one seed. Expand each $h$-th power
over $h$ replicas and average the $k$ new seeds, which are independent of each other and of the replicas:
\[
\E\,\ip{\textstyle\prod_lb(x_l,a)}^h=\ip{B_h^k}_h,\qquad
\E\bigl(\ip{b(x_1,a)}R_2\cdots R_k\bigr)^h=\ip{B_h}_hC_h^{k-1},\qquad
\E(R_1\cdots R_k)^h=C_h^k.
\]
Hence, averaging over the new row,
\[
\E\Delta_C-k\,\E\Delta_S+(k-1)\,d_y
=-\sum_{h\ge1}\frac{q^h}{h}\,\Bigl\langle B_h^k-k\,B_hC_h^{k-1}+(k-1)\,C_h^k\Bigr\rangle_h .
\]
For $B,C\ge0$ the bracket is nonnegative, by the identity
\begin{equation}\label{eq:factor}
B^k-k\,BC^{k-1}+(k-1)\,C^k=(B-C)^2\sum_{l=0}^{k-2}(k-1-l)\,B^lC^{k-2-l}.
\end{equation}
To prove \eqref{eq:factor}, take $C>0$ (the case $C=0$ is immediate) and $u=B/C$. Then
\[
u^k-1-k(u-1)=(u-1)\sum_{i=1}^{k-1}(u^i-1)=(u-1)^2\sum_{i=1}^{k-1}\sum_{l=0}^{i-1}u^l
=(u-1)^2\sum_{l=0}^{k-2}(k-1-l)\,u^l;
\]
multiply by $C^k$. Equivalently, the inequality is weighted AM--GM:
$\frac1kB^k+\frac{k-1}kC^k\ge BC^{k-1}$. For $k=3$, \eqref{eq:factor} is Vorobyev's $(B-C)^2(B+2C)$.
The polynomial $B^k-kBC^{k-1}+(k-1)C^k$ is the interpolation remainder of Franz and Leone~\cite{FL03} and
of Lelarge and Oulamara~\cite[(30)]{LO18}; it is nonnegative when $k$ is even or $B,C\ge0$,
and~\eqref{eq:factor} is one way to see this.

So every term is nonpositive. Finally, $f(K+1,L)-k f(K,L+1)+(k-1)f(K,L)$ equals the average over the
existing rows of $\E\Delta_C-k\,\E\Delta_S$, which gives \eqref{eq:local}.
\end{proof}

The clause structure enters only through the factorization $\ip{\prod_lb(x_l,a)}\to B_h^k$. It needs the
event ``the clause is violated'' to be an intersection of single-literal events, and it needs
$B_h,C_h\ge0$. For odd $k$ the sign of $B_h$ matters (as observed in~\cite{FL03} for odd clause size;
cf.~\cite[Condition~(4)]{LO18}): at $k=3$, $(B-C)^2(B+2C)<0$ when $B<-2C$. Constraints such as $k$-XORSAT
do not factor this way, and nothing is claimed for them.

\subsection{\texorpdfstring{Binomial--Poisson comparison (\cite[Lemma~4.1]{Vor26})}{Binomial--Poisson comparison}}

\begin{lemma}\label{lem:comparison}
Let $f:\N^2\to\R$ have bounded increments in each coordinate and satisfy
$f(K+1,L)-kf(K,L+1)+(k-1)f(K,L)+(k-1)d\le0$ for all $K,L\ge0$, with a constant $d$. Then for every
$a\ge0$,
\[
\E_{K\sim\Poi(a)}f(K,0)\le\E_{L\sim\Poi(ka)}f(0,L)-(k-1)\,a\,d.
\]
\end{lemma}

\begin{proof}
Let $S_N(K,L)=\sum_{j=0}^N\binom Nj(k-1)^{N-j}f(K+j,L)$. Pascal's rule gives
$S_{N+1}(K,L)=S_N(K+1,L)+(k-1)S_N(K,L)$. We show by induction on $N$, for all $K,L$ at once, that
\[
S_N(K,L)\le k^N\Bigl(f(K,L+N)-\frac{(k-1)Nd}{k}\Bigr).
\]
For $N=0$ this is an equality. Given the bound for $N$,
\[
S_{N+1}(K,L)\le k^N\bigl[f(K+1,L+N)+(k-1)f(K,L+N)-(k-1)Nd\bigr],
\]
and the hypothesis at $(K,L+N)$ bounds the bracket by $kf(K,L+N+1)-(k-1)d-(k-1)Nd$. This is the bound for
$N+1$.

At $K=L=0$, dividing by $k^N$ gives $\E_{K'\sim\Bin(N,1/k)}f(K',0)\le f(0,N)-(k-1)Nd/k$. Now average over
$N\sim\Poi(ka)$. On the left, the pair $(K',N-K')$ has weight
\[
e^{-ka}\frac{(ka)^N}{N!}\binom N{K'}\Bigl(\frac1k\Bigr)^{K'}\Bigl(\frac{k-1}k\Bigr)^{N-K'}
=e^{-a}\frac{a^{K'}}{K'!}\cdot e^{-(k-1)a}\frac{((k-1)a)^{N-K'}}{(N-K')!},
\]
so $K'\sim\Poi(a)$. On the right, $\E N=ka$. All series converge absolutely, because bounded increments
give $|f(K,L)|\le|f(0,0)|+\beta(K+L)$, with $\beta$ a bound on the absolute increments.
\end{proof}

\subsection{\texorpdfstring{The site bound (\cite[\S5]{Vor26})}{The site bound}}

\begin{lemma}\label{lem:site}
For $n\ge1$, $y>0$ and $T\ge1$,
\[
\frac1n\,\E_{L\sim\Poi(k\alpha n)}f(0,L)\le-\sum_{t=1}^T\frac{\mu_t^2}{t}+Te^{-y}.
\]
\end{lemma}

\begin{proof}
Fix the site rows. A site retains variable $i_1$ and penalizes the value $J_1$. Let $S_{v,s}$ be the set of
sites with $i_1=v$ and $J_1=s$, and put
\[
A_v=\prod_{S_{v,0}}(1-R_2\cdots R_k),\qquad B_v=\prod_{S_{v,1}}(1-R_2\cdots R_k),
\]
using each site's own rates; an empty product is $1$. Call $v$ \emph{conflicted} if both $S_{v,0}$ and
$S_{v,1}$ contain a site whose coin is $1$. A conflicted variable forces at least one violation whatever
its value, so $\Ef_a$ is at least the number of conflicted variables. Distinct $v$ use disjoint sets of
sites, so the events ``$v$ is not conflicted'' are independent, with probabilities
$G_v=A_v+B_v-A_vB_v=1-(1-A_v)(1-B_v)$. With $\delta=e^{-y}$,
$e^{-y\Ef_a}\le\prod_v\bigl(\ind{v\text{ not conflicted}}+\delta\,\ind{v\text{ conflicted}}\bigr)$, and
averaging the coins gives~\cite[(14)]{Vor26}
\[
\Phi_y\le\sum_v\log\bigl(1-(1-\delta)(1-A_v)(1-B_v)\bigr).
\]
For $x\in[0,1]$ and $\delta\in(0,1]$ one has $\log(1-(1-\delta)x)\le-\sum_{t\le T}x^t/t+T\delta$
\cite[Lemma~5.1]{Vor26}: truncate the series $-\sum_t(1-\delta)^tx^t/t$ and use $(1-\delta)^t\ge1-t\delta$
and $x^t\le1$. Hence $\Phi_y\le\sum_v\bigl[-\sum_{t\le T}((1-A_v)(1-B_v))^t/t+T\delta\bigr]$.

Now average over the rows with $L\sim\Poi(k\alpha n)$. Each site independently has $(i_1,J_1)=(v,s)$ with
probability $1/(2n)$. By Poisson thinning, the sets $S_{v,s}$ have independent $\Poi(k\alpha/2)$ sizes and
carry independent rows. For a Poisson number of independent marks $X_i$ with mean $\lambda$ and
$0\le h\le1$, $\E\prod_ih(X_i)=\exp(\lambda(\E h(X)-1))$. Taking $h=(1-R_2\cdots R_k)^j$ gives
$\E A_v^j=M_j$. Since $A_v$ and $B_v$ are independent and identically distributed,
\[
\E\bigl[((1-A_v)(1-B_v))^t\bigr]=\bigl(\E(1-A_v)^t\bigr)^2=\Bigl(\sum_{j=0}^t(-1)^j\binom tjM_j\Bigr)^2=\mu_t^2,
\]
and $\mu_t=\E(1-A_v)^t\ge0$. Summing over the $n$ variables and dividing by $n$ proves the lemma. Only
polynomials in $A_v$ and $B_v$ are integrated.
\end{proof}

\subsection{\texorpdfstring{The combined bound (\cite[Prop.~5.2]{Vor26})}{The combined bound}}

For $N\ge0$ let $F^{\mathrm{rep}}_N$ be the formula formed by the clauses of $N$ independent rows, so
positions are drawn with replacement.

\begin{proposition}\label{prop:combined}
For $n\ge1$, $y>0$ and $T\ge1$,
\[
-\frac yn\,\E\,\Ef\bigl(F^{\mathrm{rep}}_{\Poi(\alpha n)}\bigr)\le\Psi_T(k,\alpha,\rho)+Te^{-y}.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:local}, $f$ satisfies the hypothesis of Lemma~\ref{lem:comparison} with $d=d_y$, and its
increments lie in $[-y,0]$. Apply Lemma~\ref{lem:comparison} with $a=\alpha n$. With no sites there are no
coins, so $f(K,0)=-y\,\E\,\Ef(F^{\mathrm{rep}}_K)$. Bound the right side by Lemma~\ref{lem:site}. Finally,
$0<q\le1$ and $R_1\cdots R_k\le r_{\max}^k<1$, where $r_{\max}$ is the largest atom of $\rho$. So
$d_y\ge\E\log(1-R_1\cdots R_k)$, and $-(k-1)\alpha\,d_y\le-(k-1)\alpha\,\E\log(1-R_1\cdots R_k)$.
\end{proof}

\subsection{\texorpdfstring{Fixed clause count, concentration and conditioning (\cite[\S7]{Vor26})}{Fixed clause count, concentration and conditioning}}\label{sec:fixed}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $0<\varepsilon\le-\Psi_T$ and $y=\log(4T/\varepsilon)$, so that $Te^{-y}=\varepsilon/4$ and
Proposition~\ref{prop:combined} gives $-\frac yn\E\,\Ef(F^{\mathrm{rep}}_{\Poi(\alpha n)})\le-3\varepsilon/4$.
Only this consequence of $\varepsilon\le-\Psi_T$ is used below.

\emph{Fixed count.} Let $M=\lfloor\alpha n\rfloor$ and $N\sim\Poi(\alpha n)$, and build $F^{\mathrm{rep}}_N$
and $F^{\mathrm{rep}}_M$ from one i.i.d.\ sequence of row clauses. Each clause changes $\Ef$ by at most $1$, so
$|\E\,\Ef(F^{\mathrm{rep}}_N)-\E\,\Ef(F^{\mathrm{rep}}_M)|\le\E|N-M|\le(\alpha n+(\alpha n-M)^2)^{1/2}\le(\alpha n+1)^{1/2}$.
For $n$ large, $(y/n)(\alpha n+1)^{1/2}\le\varepsilon/4$, and therefore
$\E\,\Ef(F^{\mathrm{rep}}_M)\ge\varepsilon n/(2y)=cn$.

\emph{Concentration.} Reveal the $M$ clauses one at a time. Changing one clause changes $\Ef$ by at most $1$,
so the Doob martingale has increments bounded by $1$, and $\operatorname{Var}\Ef(F^{\mathrm{rep}}_M)\le M\le\alpha n$.
By Chebyshev's inequality, $\Pp(\Ef(F^{\mathrm{rep}}_M)<cn/2)\le4\alpha/(c^2n)$.

\emph{Distinct variables.} Let $\mathcal A$ be the event that each of the $M$ clauses has $k$ distinct
positions. Conditionally on $\mathcal A$ the clauses are i.i.d.\ uniform ordered $k$-tuples of distinct
variables with fair independent signs, which is exactly $F_k(n,M)$. Also
$\Pp(\mathcal A)^{-1}=\prod_{i=1}^{k-1}(1-i/n)^{-M}$. Since $-\log(1-u)\le2u$ for $u\le\frac12$, for
$n\ge2(k-1)$ this is at most $\exp(M\sum_{i<k}2i/n)=e^{k(k-1)M/n}\le e^{k(k-1)\alpha}$. (For $k=3$ this is
the constant $e^{6\alpha}$ of~\cite[(28)]{Vor26}.) Hence
$\Pp(\Ef(F_k(n,M))<cn/2)\le e^{k(k-1)\alpha}\cdot4\alpha/(c^2n)$. This is~\eqref{eq:quant}, and it gives
item~1 at $\alpha'=\alpha$. Item~2 follows because a satisfiable formula has $\Ef=0<cn/2$.

\emph{Monotonicity.} For $\alpha'\ge\alpha$, realize $F_k(n,\lfloor\alpha'n\rfloor)$ as
$F_k(n,\lfloor\alpha n\rfloor)$ plus further independent clauses. Adding clauses does not decrease $\Ef$, so
items~1 and~2 hold for $\alpha'$ with the same $c$.

\emph{No repeated clauses ($k\ge3$).} There are $2^k\binom nk$ distinct clauses, and each clause of
$F_k(n,M)$ is uniform among them. The probability of a repeat among $M$ clauses is at most
$\binom M2\big/\bigl(2^k\binom nk\bigr)=O(n^{2-k})\to0$. Conditioning on no repeat gives uniform sampling
without replacement and multiplies the probabilities of the bad events by at most
$1/(1-o(1))$~\cite[\S7]{Vor26}.
\end{proof}

\begin{remark}[constants]\label{rem:const}
For the rows of Table~\ref{tab:cert} marked ``main bound'', $\varepsilon$, $y=\log(4T/\varepsilon)$ and
$c=\varepsilon/(2y)$ are approximately: $(5.991\cdot10^{-6},\,19.65,\,1.52\cdot10^{-7})$ for $k=4$;
$(6.815\cdot10^{-6},\,19.52,\,1.75\cdot10^{-7})$ for $k=5$; $(3.077\cdot10^{-6},\,20.32,\,7.6\cdot10^{-8})$
for $k=6$; and $(3.153\cdot10^{-6},\,20.98,\,7.5\cdot10^{-8})$ for $k=7$. The finite-$n$
bound~\eqref{eq:quant} is therefore very weak. Only its limit matters here.
\end{remark}

\begin{remark}\label{rem:k2}
The argument up to the no-repeat step works for $k=2$, so Theorem~\ref{thm:A} also holds for random
$2$-SAT with repeats allowed. Nothing in the proof uses the existence of a limiting threshold.
\end{remark}

\section{Exact certificates}\label{sec:cert}

\subsection{Reduction to integer arithmetic}\label{sec:reduction}

The rows of Table~\ref{tab:cert} use the rate laws of Table~\ref{tab:laws}, whose atoms and weights are
dyadic or decimal rationals.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
law & atoms $r_i$ & weights $p_i$\\
\midrule
$\rho_4$ & $(32928,\,230685,\,546706,\,817954,\,979317)\cdot2^{-20}$ & $(35654,\,338568,\,424012,\,211574,\,38768)\cdot2^{-20}$\\
$\rho_4'$ & $(0.5207,\,0.1777,\,0.8285)$ & $(0.487,\,0.314,\,0.199)$\\
$\rho_5$ & $(258427,\,545471,\,594246,\,841600)\cdot2^{-20}$ & $(319447,\,307758,\,271286,\,150085)\cdot2^{-20}$\\
$\rho_5'$ & $(0.56479,\,0.26621,\,0.7706)$ & $(0.49957,\,0.35494,\,0.14549)$\\
$\rho_6$ & $(329610,\,571898,\,779259)\cdot2^{-20}$ & $(338916,\,580027,\,129633)\cdot2^{-20}$\\
$\rho_7$ & $(349696,\,594412,\,453454)\cdot2^{-20}$ & $(259635,\,699188,\,89753)\cdot2^{-20}$\\
$\rho_3$ & $(1/20,\,2/5,\,17/20)$ & $(1/4,\,1/2,\,1/4)$\\
\bottomrule
\end{tabular}
\caption{Rate laws $\rho=\sum_ip_i\delta_{r_i}$, with the atoms in the order of the job files. $\rho_3$ is
Vorobyev's law~\cite[(3)]{Vor26}.}
\label{tab:laws}
\end{table}

Let $\rho=\sum_ip_i\delta_{r_i}$ have rational atoms and weights. The laws of $R_2\cdots R_k$ and
$R_1\cdots R_k$ are finite and rational, so each $\nu_j=\sum_vw_v(1-v)^j$ is an exact rational. Put
$\lambda=k\alpha/2$. Apart from rational operations, $\Psi_T$ involves the exponentials
$M_j=e^{\lambda(\nu_j-1)}$, $j\le T$, and the logarithms $-\log(1-z)$ at the finitely many values $z$ of
$R_1\cdots R_k$. We work with \emph{grid numbers}: an integer $X$ stands for $X/2^P$, as in
Lemma~\ref{lem:exp}. The following three lemmas bound $\Psi_T$ above by an exact rational. They
port~\cite[\S6.1]{Vor26} to general $k$.

\begin{lemma}[exponential enclosure]\label{lem:exp}
Let $P,s\ge0$, let $X\le0$ be an integer, $x=X/2^P$ and $x_0=x/2^s$. Put
$a_0=\max\bigl(0,\lfloor2^P(1+x_0)\rfloor\bigr)$, $b_0=\lceil2^P/(1-x_0)\rceil$,
$a_{i+1}=\lfloor a_i^2/2^P\rfloor$ and $b_{i+1}=\lceil b_i^2/2^P\rceil$. Then $a_s\le2^Pe^x\le b_s$.
\end{lemma}

\begin{proof}
For $x_0\le0$, $1+x_0\le e^{x_0}$, and $e^{-x_0}\ge1-x_0>0$ gives $e^{x_0}\le1/(1-x_0)$. Hence
$a_0/2^P\le e^{x_0}\le b_0/2^P$; when $a_0=0$ the lower bound is trivial. If $a_i/2^P\le e^{2^ix_0}\le
b_i/2^P$, then squaring these nonnegative numbers and rounding outward gives the same statement for $i+1$.
At $i=s$, $e^{2^sx_0}=e^x$.
\end{proof}

Since $\nu_j\le1$, grid enclosures $X_j^-\le2^P\lambda(\nu_j-1)\le X_j^+\le0$, together with monotonicity
of $e^x$, give grid enclosures $l_j\le2^PM_j\le u_j$.

\begin{lemma}[alternating sums]\label{lem:alt}
If $l_j\le2^PM_j\le u_j$ for all $j\le t$, then
\[
L_t:=\sum_{j\text{ even}}\binom tjl_j-\sum_{j\text{ odd}}\binom tju_j\le2^P\mu_t.
\]
Consequently $-\sum_{t\le T}\mu_t^2/t\le-4^{-P}\sum_{t\le T}\bigl\lfloor\max(0,L_t)^2/t\bigr\rfloor$.
\end{lemma}

\begin{proof}
The first claim is termwise. The second uses $\mu_t\ge0$ (Lemma~\ref{lem:site}), which gives
$\max(0,L_t)^2\le4^P\mu_t^2$.
\end{proof}

\begin{lemma}[logarithm]\label{lem:log}
For rational $z\in[0,1)$ and $H\ge1$,
\[
-\log(1-z)\le\sum_{h=1}^H\frac{z^h}h+\frac{z^{H+1}}{(H+1)(1-z)}.
\]
\end{lemma}

\begin{proof}
$\sum_{h>H}z^h/h\le(H+1)^{-1}\sum_{h>H}z^h$.
\end{proof}

Vorobyev~\cite[\S6.2]{Vor26} takes $H=32$ with the weaker tail $z^{33}/(1-z)$. Rounding every term of
Lemma~\ref{lem:log} up on the grid gives integers $\Lambda_z\ge2^P(-\log(1-z))$. Let $w_z$ be the
probability that $R_1\cdots R_k=z$. By Lemmas~\ref{lem:exp}--\ref{lem:log}, the exact rational
\begin{equation}\label{eq:psi1}
\Psi^{(1)}=-4^{-P}\sum_{t=1}^{T}\Bigl\lfloor\frac{\max(0,L_t)^2}{t}\Bigr\rfloor
+(k-1)\,\alpha\,2^{-P}\sum_zw_z\Lambda_z
\end{equation}
satisfies $\Psi^{(1)}\ge\Psi_T$: its first term bounds the site part of~\eqref{eq:Psi} and its second
term the clause part.

\subsection{Three programs}\label{sec:programs}

A row is accepted when programs~1 and~2 each return an exact rational upper bound below zero. The printed
value in Table~\ref{tab:cert} is the larger of the two, rounded up (toward zero) to five significant
digits. Program~3 then checks, again exactly, that its own upper bound does not exceed the printed value.
Each program alone therefore suffices for Theorem~\ref{thm:B}.

All three programs are short Python scripts that use only the standard library, and they share no code.
Each tests the sign of its final bound in exact rational arithmetic (\texttt{fractions.Fraction});
program~3 also tests the printed values of Table~\ref{tab:cert}.

\paragraph{Program 1 (\texttt{cert\_grid.py}).} This is the direct port of~\cite[\S6]{Vor26}, and it
computes~\eqref{eq:psi1}.
\begin{itemize}
\item It enumerates the product laws exactly, with multinomial weights over multisets.
\item It encloses $\nu_j$ from exact integer powers with a common denominator, floored and ceiled to the
grid. For dyadic laws the division is an exact shift.
\item It encloses $M_j$ by Lemma~\ref{lem:exp} with $s=T+240$ squarings at $P=2T+480$ bits. The $M_j$
enclosures have width below $2^{-752}$ for $T=512$ and below $2^{-1266}$ for $T=1024$.
\item It then applies Lemmas~\ref{lem:alt} and~\ref{lem:log}, with $H=256$ ($k=3,4$), $128$ ($k=5$) or
$64$ ($k=6,7$) logarithm terms.
\end{itemize}

\paragraph{Program 2 (\texttt{verify\_taylor.py}).} It uses different arithmetic at every step and outputs
an exact rational $\Psi^{(2)}\ge\Psi_T$.
\begin{itemize}
\item Product laws come from iterated convolution.
\item $\nu_j$ comes from directed-rounding iteration on the grid $2^{-Q}$, $Q=2T+520$.
\item For $x\le0$ write $x=-m+\varphi$ with $m=\lfloor-x\rfloor$ and $\varphi\in(-1,0]$. Then $e^{-1}$ is
enclosed by its alternating Taylor series truncated at degree $I$, with remainder at most $1/(I+1)!$, and
$e^{-m}$ by $m$ outward-rounded products. $e^\varphi$ is enclosed by its Taylor terms of degree below $I'$,
with directed rounding, plus the Lagrange remainder bound $|\varphi|^{I'}/I'!$; here $e^\xi\le1$ for
$\xi\le0$.
\item $\mu_t$ comes from the difference table $D_0(j)=M_j$, $D_{s+1}(j)=D_s(j)-D_s(j+1)$, so that
$D_s(j)=\E[A_v^j(1-A_v)^s]\in[0,1]$ and $\mu_t=D_t(0)$. It is evaluated in interval arithmetic, with each
interval intersected with $[0,1]$.
\item $-\log(1-z)=2\operatorname{artanh}w$ with $w=z/(2-z)$. After $i$ terms of the odd series the tail is at
most $2w^{2i+1}/((2i+1)(1-w^2))$.
\end{itemize}

\paragraph{Program 3 (\texttt{independent\_check.py}).} It was written later, from the
definition~\eqref{eq:Psi} and Tables~\ref{tab:cert} and~\ref{tab:laws}, and uses a different method at
every step. It computes a two-sided enclosure $\Psi^{\mathrm{lo}}\le\Psi_T\le\Psi^{\mathrm{up}}$.
\begin{itemize}
\item Product laws come from full tuple enumeration.
\item $\nu_j$ comes from exact powers, rounded per value.
\item $M_j=e^{-\lambda}e^{\lambda\nu_j}$. Here $e^z$ for $z\ge0$ comes from the positive Taylor series:
the floored partial sum is a lower bound, and the ceiled partial sum plus twice the next term is an upper
bound once $i+2>2z$, where $i$ is the index of the last term kept.
\item Both endpoints of every $\mu_t$ are computed.
\item $-\log(1-z)$ is enclosed by exponential inversion. A candidate $U$ is accepted as an upper bound
only if $(1-z)$ times a lower bound for $e^U$ is at least $1$. It is accepted as a lower bound only if
$(1-z)$ times an upper bound for $e^U$ is at most $1$. Both are exact integer tests; floating point only
proposes candidates.
\end{itemize}

\subsection{Results}

Every row of Table~\ref{tab:cert} is certified negative by each program. Table~\ref{tab:verify} records
the agreement.
\begin{itemize}
\item In every row and for every $t\le T$, the lower bound $L_t$ for $\mu_t$ is positive, so the clipping
$\max(0,L_t)$ is never active. The smallest is $L_T$, which lies between $3.0\cdot10^{-4}$ and
$1.8\cdot10^{-3}$ in the rows with $k\ge4$.
\item The bounds of programs~1 and~2 differ by at most $3.4\cdot10^{-39}$, in the row $(4,9.9325)$, where
program~1's logarithm tail is the looser. In every other row they differ by less than $10^{-57}$.
\item Program~2's bounds lie inside program~3's enclosures, and program~1's lie at most $4\cdot10^{-39}$
above them. Each printed value in Table~\ref{tab:cert} is the larger of the two upper bounds, rounded up.
\item The margins $|\Psi_T|\ge3\cdot10^{-6}$ exceed the widths of program~3's enclosures by factors above
$10^{125}$.
\end{itemize}
The row $k=3$ reproduces~\cite[\S6.2]{Vor26}. Program~1 gives site part
$\le-0.76119275415501030628$, clause part $\le0.76118155160977187653$ and
$\Psi_{128}\le-1.12025452384297593\cdot10^{-5}$. Vorobyev prints $-0.7611927541550103$,
$+0.7611815516097719$ and $-0.000011202545238429759$. All printed digits agree.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$k$, $\alpha$, $T$ & \begin{tabular}[b]{@{}c@{}}$\Psi_T$ (program 3,\\ 11 significant digits)\end{tabular} & enclosure width & $|\Psi^{(1)}-\Psi^{(2)}|$ & time 1 / 2 / 3 (s)\\
\midrule
$4$, $9.9325$, $512$ & $-5.9911311298\cdot10^{-6}$ & $1.2\cdot10^{-139}$ & $3.4\cdot10^{-39}$ & $1.1$ / $1.8$ / $0.4$\\
$4$, $9.933$, $512$ & $-2.3471868442\cdot10^{-5}$ & $7.2\cdot10^{-140}$ & $9.7\cdot10^{-85}$ & $0.9$ / $1.3$ / $0.2$\\
$5$, $21.1175$, $512$ & $-6.8148415660\cdot10^{-6}$ & $3.8\cdot10^{-154}$ & $5.7\cdot10^{-69}$ & $1.0$ / $1.5$ / $0.6$\\
$5$, $21.118$, $512$ & $-7.9502507651\cdot10^{-6}$ & $2.6\cdot10^{-154}$ & $1.7\cdot10^{-80}$ & $0.9$ / $1.3$ / $0.4$\\
$6$, $43.372$, $512$ & $-3.0769866938\cdot10^{-6}$ & $6.2\cdot10^{-186}$ & $2.3\cdot10^{-58}$ & $0.9$ / $1.3$ / $0.7$\\
$7$, $87.786$, $1024$ & $-3.1533464260\cdot10^{-6}$ & $1.5\cdot10^{-188}$ & $9.7\cdot10^{-117}$ & $9.2$ / $9.3$ / $5.2$\\
$7$, $87.79$, $1024$ & $-3.3580288540\cdot10^{-5}$ & $1.5\cdot10^{-188}$ & $9.7\cdot10^{-117}$ & $9.3$ / $9.5$ / $5.2$\\
$3$, $4.268$, $128$ & $-1.1202545238\cdot10^{-5}$ & $5.0\cdot10^{-132}$ & $3.1\cdot10^{-60}$ & $0.03$ / $0.06$ / $0.01$\\
\bottomrule
\end{tabular}
\caption{Verification of Table~\ref{tab:cert}. Program~3's two-sided enclosure gives $\Psi_T$ to eleven
significant digits. The fourth column is the difference between the upper bounds of programs~1 and~2.
Each run used one core of a laptop and at most $33$\,MB of memory. Times are from the original runs; the
archived $k\le6$ outputs are a rerun with identical exact bounds.}
\label{tab:verify}
\end{table}

\subsection{Reproducing the certificates}

The companion archive~\cite{code} contains the three programs, the law-search script used to find the laws
(\texttt{opt\_law.py}, a heuristic optimizer that is not part of any certificate), the job files, the
outputs of the runs reported here, and SHA-256 checksums. The certificate programs need Python~3.9 or later
and nothing beyond the standard library, and they run on Linux or macOS (they use \texttt{signal.alarm} and
\texttt{resource}). With the archive's layout, the commands
{\small
\begin{verbatim}
python3 cert_grid.py      jobs/k3to6.json out_k3to6.json
python3 verify_taylor.py  jobs/k3to6.json vout_k3to6.json --primary out_k3to6.json
python3 cert_grid.py      jobs/k7.json    out_k7.json
python3 verify_taylor.py  jobs/k7.json    vout_k7.json    --primary out_k7.json
python3 independent_check.py check.json k3 k4a k4b k5a k5b k6 k7a k7b
\end{verbatim}
}
recompute every row of Table~\ref{tab:cert}. Each output stores the exact rational bound
(\texttt{psi\_upper\_exact}) and the field \texttt{certified\_negative}. The outputs of programs~1 and~2
also record the SHA-256 digests of the script and the job file. The \texttt{-{}-primary} option makes
program~2 report its difference from program~1. Each row takes at most about ten seconds.

\section{Discussion}\label{sec:discussion}

\subsection{Comparison with the cavity method}\label{sec:cavity}

A valid upper bound cannot lie below the true threshold. If the cavity predictions are exact, the zero
crossings of $\Psi_T$ for optimized laws must therefore stay at or above them. A formula error that
lowered $\Psi_T$ would tend to show up as a crossing below them. Table~\ref{tab:cavity} compares the
heuristic crossings of our optimized laws (floating-point zeros of $\Psi_T$, not certified) with the two
cavity estimates of~\cite[Table~1]{MMZ06}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccccc@{}}
\toprule
$k$ & population dynamics & seventh-order series & crossing of optimized law (heuristic) & certified\\
\midrule
4 & $9.931$ & $9.938$ & $\approx9.9324$ & $9.9325$\\
5 & $21.117$ & $21.118$ & $\approx21.1173$ & $21.1175$\\
6 & $43.37$ & $43.372$ & $\approx43.3718$ & $43.372$\\
7 & $87.79$ & $87.785$ & $\approx87.7856$ ($T=1024$) & $87.786$\\
\bottomrule
\end{tabular}
\caption{Cavity estimates of $\alpha_k$~\cite{MMZ06} and our bounds.}
\label{tab:cavity}
\end{table}

Mertens, M\'ezard and Zecchina~\cite{MMZ06} treat the population-dynamics values as their results; the
series in $2^{-k}$ is accurate only for larger $k$. At $k=4$, its successive orders move from $10.244$ to
$9.938$. A single population run in~\cite[Fig.~4]{MMZ06} gives $9.9324$ at $k=4$. Our certified $9.9325$
is above the population value $9.931$ and within $10^{-4}$ of that run. Several three-, four- and
five-atom laws converge to the same crossing, $9.9324$. At $k=5$, $21.1175$ lies between the two
estimates. At $k=6$, $43.372$ equals the series value and exceeds the population value. So at $k=4,5,6$
the certified values are at or above the population values; at $k=7$, $87.786$ is below the printed
$87.79$ but agrees with it to the two printed decimals.

\paragraph{The case $k=7$.} The bound $87.786$ lies between the two cavity estimates
of~\cite[Table~1]{MMZ06}: the seventh-order series gives $87.785$, and population dynamics gives $87.79$,
printed to two decimals without an error bar. So $87.786$ is consistent with the cavity prediction, but
tightly. The theorem of~\cite{DSS22} applies only for $k\ge k_0$ with $k_0$ not explicit. Rigorous lower
bounds at $k=7$ are far below, for example $84.82$ from the second-moment method~\cite{AP04}. At $k=4,5,6$
the series exceeds the population value. This suggests that the cavity prediction for $\alpha_7$ is at or
slightly below $87.785$. A precise cavity computation giving a value above $87.786$ would be inconsistent
with our certificate: either the cavity prediction would fail at $k=7$ or there would be an error here.
The row at $87.79$ uses the same law and adds no logical strength, by monotonicity in $\alpha'$. We include
it because it does not sit below the printed population value.

\paragraph{Why the crossings sit at the cavity values (heuristic).} As $T\to\infty$, and at the optimal
law, $\Psi_T$ becomes the zero-temperature one-step replica-symmetry-breaking (survey propagation) functional
of $k$-SAT. Its site term is $\E\log(A+B-AB)$ and its clause term is
$-(k-1)\alpha\,\E\log(1-\prod_lR_l)$. Its zero is the cavity threshold. This explanation is not used in any
proof. It also indicates that this functional cannot certify much below the values in
Table~\ref{tab:cavity}.

\subsection{Two consistency checks}

\emph{$k=2$.} By Remark~\ref{rem:k2}, Theorem~\ref{thm:A} holds for $k=2$ with repeated clauses, where the
threshold is $1$~\cite{CR92,Goe96}. So $\Psi_T(2,\alpha,\rho)\ge0$ must hold for every law when
$\alpha<1$. For a law concentrated at a small rate $r$, a second-order expansion gives
$\Psi_T\approx r^2\alpha(1-\alpha)$, which changes sign exactly at $\alpha=1$. A numerical search over two-
to five-atom laws at $\alpha=0.98$ converged toward the point mass at $0$, where $\Psi_T=0$; the best value
found was $\Psi_{256}\approx+2\cdot10^{-14}>0$. This checks the $k$-dependent constants $k\alpha/2$ and
$(k-1)\alpha$ at $k=2$.

\emph{$k=3$.} The best five-atom law we found at $T=1024$ crosses at about $4.26679$. This lies within the
cavity estimate $4.26675\pm0.00015$~\cite[(43)]{MMZ06}, above its central value, and is consistent with
Vorobyev's $4.266785$, which uses a continuous coin density~\cite{Vor26b}.

\subsection{What is not covered}

\begin{itemize}
\item \emph{Optimality.} The laws are not optimal. Several laws with three to five atoms give nearly the
same crossing (\S\ref{sec:cavity}); judging from this and Table~\ref{tab:cavity}, a continuous density
could lower the $k=4$ value only marginally. For $k\le6$ we used $T=512$: in our diagnostics, raising $T$
above $512$ lowers $\Psi_T$ by the tail $\sum_{t>512}\mu_t^2/t$, which is estimated to be below
$3\cdot10^{-7}$, about a tenth of the smallest margin. For $k=7$ we used $T=1024$.
\item \emph{Larger $k$.} The method applies verbatim for $k\ge8$, but we computed no certificates there.
\item \emph{Finite $n$.} The constants in~\eqref{eq:quant} are very weak (Remark~\ref{rem:const}).
\item \emph{Partition function.} Vorobyev's partition-function formulation~\cite[\S8]{Vor26} is not treated.
\item \emph{Formal verification.} Vorobyev's proof for $k=3$ is formalized in Lean~4~\cite[App.~A]{Vor26}.
The present general-$k$ argument and certificates are not formally verified. The certificates rest on
three separately written exact programs.
\end{itemize}

\end{document}